\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{A finite test for Virasoro primary multiplicities}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Which holomorphic scalar modular characters have nonnegative integral
Virasoro primary multiplicities at every weight? For integral weights
and positive central charge $c$ divisible by eight, test through weight
$\lfloor c/24\rfloor$ and one weight further exactly when $24$ divides
$c$. This is the shortest initial segment that always suffices.
Every later multiplicity is a nonnegative integer combination of the
tested ones. With one vacuum the latest possible first nonvacuum
primary occurs at weight $\lfloor c/24\rfloor+1$, and a unique
character attains this gap.

For correlated spectra a finite rectangle suffices. After rescaling,
the nonnegative real arrays are precisely the no-signalling tables
up to normalization. Mixtures of product spectra give the local tables.
These are tests of formal characters. Existence of a conformal field
theory requires additional conditions.

\end{abstract}

\section{How late can the first primary appear?}

At central charge 24 the modular function $j-744+a_1$ has
nonnegative state counts for every nonnegative integer $a_1$.
Yet the number of primary states at weight two is $196883-a_1$.
Too many states at weight one leave too little room for their
descendants. If this obstruction is absent, can it first appear
at a much higher weight?

\begin{statementblock}{Theorem}{cutoff}{Where to stop}

For a scalar modular spectrum with positive central charge \(c\) divisible by eight and integral conformal weights, test the primary counts through \(\lfloor c/24\rfloor\). Test one further weight exactly when \(24\) divides \(c\). If these counts are nonnegative integers then so are all the rest, and no shorter initial segment works for arbitrary integral modular data. This tests formal characters only.

\end{statementblock}

\noindent
Write $k=\lfloor c/24\rfloor$. One vacuum and no primaries at weights
$1,\ldots,k$ fix the character. The first nonvacuum primary occurs at
$k+1$ by strict tail positivity or, for $24\mid c$, by the positive
capacity $A$ in Section~\ref{sec:1}. In the latter case, with no primaries
at $1,\ldots,k-1$, the counts at $k,k+1$ can be \emph{any} nonnegative
integer pair summing to $A$.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{r|rrrrrr}
Central charge $c$ & 8 & 16 & 24 & 32 & 40 & 48\\ \hline
Last free weight & 0 & 0 & 1 & 1 & 1 & 2\\
Last weight to test & 0 & 0 & \textcolor{accent}{\textbf{2}} & 1 & 1 & \textcolor{accent}{\textbf{3}}\\
Latest first nonvacuum primary & 1 & 1 & 2 & 2 & 2 & 3
\end{tabular}
\end{center}

Witten counts states using Hecke sums~\cite[Eq.~(3.10)]{witten}.
We also treat charges divisible by eight but not by 24 using a
threefold operator~\cite{ashrafi}.
Removing the descendants introduces signs. We reserve one oscillator
color to absorb these signs, then count how many choices the other
colors leave. This gives the last inequality and proves that every
later coefficient is safe. The final section interprets the resulting
linear constraints using no-signalling tables~\cite{barrett,ww}.
The interpretation is algebraic. It makes no claim about the
measurements available in a physical theory.

\section{Which modular functions pass every primary test?}\label{sec:1}

Let \(q=e^{2\pi i\tau}\), \(\Phi(q)=\prod_{i\ge1}(1-q^i)\), \(c\in8\mathbb Z_{>0}\) and \(c/24=k+\rho\) with \(k\) integral, \(0\le\rho<1\). Suppose \(Z\) is holomorphic in the upper half-plane, invariant under \(S:\tau\mapsto-1/\tau\), with convergent expansion

\[ q^{c/24} Z=\sum_{s\ge0}a_s q^s
 =\Phi(q)^{-1}\left(b_0(1-q)+\sum_{s\ge1}b_s q^s\right).\]

Thus under \(T:\tau\mapsto\tau+1\) the multiplier is \(e^{-2\pi i\rho}\). The \(a_s\) count states, the \(b_s\) count Virasoro primaries using the usual vacuum subtraction. This is the character convention for \(c>1\) without extra null states. Use \(b_0=1\) for a single vacuum. For linear statements allow an arbitrary leading coefficient.

\begin{statementblock}{Theorem}{positive}{Free data and the last inequality}

The values \(b_0,\ldots,b_k\) freely and uniquely specify \(Z\). All primary coefficients are nonnegative integers if and only if this holds through

\[ L(c)=k+\mathbf 1_{\rho=0}.\]

In the integral-pole case the extra condition is exactly

\[ b_{k+1}=\sum_{m=1}^k a_{k-m}
       \left(m C(m)+[q^{m+1}]\Phi\right)-a_k\ge0,              \tag{1}\]

where \(C(m)=[q^m]j\) for the classical modular invariant \(j=q^{-1}+744+\cdots\). Every untested \(b_s\) is a linear combination of the tested ones with nonnegative integer coefficients independent of \(Z\). The same criterion applies to real nonnegativity. When these tests pass and \(b_0=1\), every untested coefficient is strictly positive.

\end{statementblock}

The cutoff is minimal among consecutive tests when the inputs can be arbitrary integral modular data. For \(\rho\ne0\), \(b_k\) itself is free when \(k>0\). For \(\rho=0\), increasing \(b_k\) alone eventually violates (1). In particular there is a genuine last inequality even though state degeneracies can all be positive.

\href{https://arxiv.org/pdf/0706.3359\#page=34}{Witten, (3.10) and the discussion following it} uses Hecke sums with positive multiplicities for states. \href{https://arxiv.org/pdf/2004.04424\#page=8}{Ashrafi, Definition 3.1 and Theorems 3.2 and 3.6} gives the threefold operator. We derive its expansion directly. The fixed shift in (41) of v3 and \href{https://link.springer.com/content/pdf/10.1007/JHEP09(2020)083.pdf\#page=9}{published (3.5)} misses the index dependence for this seed. Already index two gives \(q^{-2/3}+496q^{1/3}+\cdots\). Removing descendants multiplies by the signed Euler product. For example at \(c=24\) the function \(j-744+a_1\) has \(b_2=196883-a_1\) even for arbitrarily large positive \(a_1\). No consistency of operator products follows from this criterion.

\subsection{The basis and its coefficients}\label{the-basis-and-its-coefficients}

Use \(e=1\) for \(\rho=0\), \(e=3\) otherwise. Put \(t=q^{1/e}\). Use the seed \(f=j-744\) for \(e=1\) and \(f=E_4/\eta^8\) for \(e=3\), with \(E_4=1+240\sum_{n\ge1}\sigma_3(n)q^n\) and \(\eta=q^{1/24}\Phi\). In both cases

\[ f=t^{-1}+\sum_{r\ge1}C_e(r)t^r,\qquad
 f+744\mathbf 1_{e=1}
 =t^{-1}E_4(q)^{3/e}\Phi(q)^{-24/e}.\]

Here \(C_1(r)=C(r)\). For indices \(m=e(c/24-i)>0\), \(0\le i\le k\), let

\[ F_m=\sum_{ad=m}\sum_{b=0}^{d-1} f((a\tau+eb)/d).\]

The triangular matrices give the ordinary index-\(m\) lattice representatives since \((e,d)=1\). The root-of-unity sum gives

\[ F_m=t^{-m}+\sum_{l>0} t^l
       \sum_{d\mid(m,l)}(m/d) C_e(ml/d^2).                    \tag{2}\]

Indeed for original denominator \(d\) only input exponents divisible by \(d\) survive, and one then renames \(a\) as the divisor. Positive output exponents satisfy \(l\equiv-m\bmod e\). This proves the \(T\) law. For \(S\), reducing the right translate of a representative to another representative uses a left unimodular matrix. When \(e=3\) that matrix reduces to \(\pm S\) modulo three, since both triangular representatives reduce to diagonal matrices with equal determinant and nonzero entries on the diagonal. The character of \(E_4/\eta^8\) is trivial there. Indeed it is one on \(S\) and a primitive cube root on \(T\) by the classical transformation laws. It factors through \(\mathrm{PSL}_2(\mathbb F_3)\simeq A_4\) by the quotient by the normal four-group, since the images of \(S,T\) have orders two and three there before the quotient. Thus all summands transform as required after permutation.

Consequently

\[ Z=\sum_{i:\ i<c/24}a_i F_{e(c/24-i)}
       +\mathbf 1_{\rho=0}a_k .\]

Any difference has zero limit at the cusp and its cube is holomorphic on the compact modular curve, hence zero. The primary and state prefixes are related by a unit triangular integer change of coordinates. The map from primaries to states is nonnegative since \((1-q)/\Phi\) has nonnegative coefficients.

\subsection{The signed coefficient estimate}\label{the-signed-coefficient-estimate}

Let \(H_m(l)=[t^l]\Phi(q)F_m\) for \(l>0\) in the output residue class. We prove

\[ \begin{array}{ll}
 e=3: & H_m(l)>0,\\
 e=1: & H_m(l)>H_m(1)=m C(m)+[q^{m+1}]\Phi>0
                           \quad(l\ge2).
 \end{array}                                                   \tag{3}\]

The only signed input needed is Euler\textquotesingle s pentagonal theorem, \(|[q^s]\Phi|\le1\). Write \(N=ml\), \(M=(N+1)/e\) and

\[ T_N=[q^M]E_4^{3/e}\Phi^{-24/e}\Phi(q^m).\]

Multiplying the \(d=1\) term of (2) by \(\Phi\) takes every \(m\)th coefficient of the seed. Therefore its contribution divided by \(m\) is \(T_N\) up to omitted constant and negative seed terms. Explicitly, coefficient \([q^i]\Phi\) shifts the seed index to \(ml-emi\). Index zero costs at most 744 for \(e=1\) and nothing otherwise. Index \(-1\) can occur only when \(m=1\), in which case it is exactly restored by \(t^{-m}\) in (2). The separate negative power for \(m>1\) costs at most one after division. Hence

\[ H_m(l)/m\ \ge\
 T_N-744\mathbf 1_{e=1}-1/m-
 \sum_{\substack{d\mid m\\d\ge2}}\frac1d
 \sum_{\substack{1\le j\le l/d\\dj\equiv l\bmod e}} C_e(mj/d).
                                                               \tag{4}\]

The coefficient \(T_N\) counts objects with a nonnegative \(E_4^{3/e}\) decoration and \(24/e\) colors of partition parts, with multiples of \(m\) forbidden in just one color. Ignore that color completely. This leaves 23 or 7 unrestricted colors.

\textbf{Suppressing other divisors.} An object in the inner sum has size \(s=(mj/d+1)/e\le(N/4+1)/e\). Keep its decoration and encode each pair of partition colors by one color, sending part size \(i\) to \(2i\) or \(2i-1\) according to the source color. This is reversible. The resulting size is at most \(2s\). Fill the remaining size with ones in reserved colors. With \(h=M-2s\ge(N/2-1)/e\), there are at least \(\binom{h+p-1}{p-1}\) fillings using \(p\) spare colors. The nonempty sum has \(m\ge2\) and \(N\ge4\). The total weight of terms is at most \(l\sum_{d\ge2}d^{-2}<2l/3\le N/3\). There is no need to distinguish different terms under the injection, since we bound each by a fraction of the same total.

\begin{itemize}
\tightlist
\item
  For \(e=3\) take \(p=3\). The number of fillings is at least \((N+4)(N+10)/72\). Thus the divisor sum costs at most \(0.92 T_N\) since \(24N/((N+4)(N+10))<0.92\). Here \(T_N\ge248-1\) by retaining a degree-one decoration or one colored part and padding to size \(M\) in a fixed color. Equation (4) proves strict positivity, also for an empty sum.
\item
  For \(e=1\) take \(p=5\). Since \(h\ge N/4\) the fill count is at least \(5h\ge5N/4\). The sum costs at most \(4T_N/15\).
\end{itemize}

\textbf{Beating the first level.} For \(e=1,l\ge2\), compare with objects of size \(m+1\) counted by \(C(m)\). Pair sixteen of the 24 colors into eight pairs and keep the other eight unchanged. Use the preceding encoding, which occupies 16 colors, with seven colors reserved. Assign the 24 roles by a uniform permutation. With probability at least \(1/3\) the encoded size is at most \(2(m+1)-2\). Indeed a decoration of size at least two already saves two units relative to doubling. A specified part of size at least two saves two if unchanged. Otherwise each unit of decoration saves one and every part is a one. A one saves one in 16 of the 24 roles (unchanged or odd). Two specified ones save two with probability at least \((16/24)(15/23)\), allowing equal colors. This exhausts the cases since \(m+1\ge2\).

For some fixed assignment at least one third of the objects therefore leave room for at least one padding part since \(M\ge2m+1\). They have at least seven distinct fillings each. Thus \(T_N\ge(7/3)C(m)\). In (4) this leaves \((11/15)(7/3)C(m)-744-1/m>C(m)+1/m\), using \(C(m)\ge196884\) by padding the degree-two objects. The formula for \(H_m(1)\) follows directly from (2), proving (3).

\subsection{From signs to the exact cone}\label{from-signs-to-the-exact-cone}

If \(\rho\ne0\), every heavy coefficient is a positive integer combination of the \(a_i\) through level \(k\) by (3), with the vacuum adjustment \(+b_0\) if the level is one. If \(\rho=0\), write \(u_n=[q^n]\Phi\). Equation (1) is the \(n=1\) case of

\[ b_{k+n}=\sum_{m=1}^k a_{k-m}H_m(n)+u_n a_k .\]

For \(n>1\) and \(u_n=-1\) replace \(-a_k\) using (1), leaving \(b_{k+1}\) and strictly positive differences in (3). For \(u_n\ge0\) no replacement is needed. This proves the theorem.

In particular the freedom in the first \(k-1\) positive levels is unrestricted. Given their multiplicities and \(b_0\), the integer interval for \(b_k\) starts at zero and ends at

\[ A=\sum_{m=1}^k a_{k-m}H_m(1)-a_k\big|_{b_k=0}.\]

Indeed \(a_k|_{b_k=0}\le\sum_{m=1}^k b_{k-m} p(m)\) with \(p\) the partition function. We have \(H_m(1)>p(m)\) by padding single-color partitions with one part in another color in the seed, and \(a_i\ge b_i\) (including \(a_1=b_1\)). Thus \(A\) has positive integer coefficients in all earlier primary coordinates. The integral monoid is generated by taking a single earlier primary with any integer assignment from zero to its capacity. Split the last multiplicity greedily across the individual units of earlier primaries. This is a statement about formal modular spectra where a leading coefficient of zero is allowed.

\section{Correlated spectra require only a finite rectangle}\label{sec:2}

Use any finite number of upper half-plane variables and an absolutely convergent Fourier series supported on nonnegative integer weights in each coordinate after the respective shifts \(c_i/24\). Assume simultaneous \(S\) invariance and that the function is nonzero at the all-\(i\) point (all arguments equal to the imaginary unit). This last condition follows from nonnegative state counts and a nonzero spectrum. A right-moving variable can be written as \(-\bar\tau\) and treated as independent by analytic continuation from the physical slice in two variables.

Each \(T_j\) acts by a scalar \(\lambda_j=e^{-2\pi i c_j/24}\). Conjugating it by simultaneous inversion gives the same multiplier for \(S_j T_j S_j^{-1}\). Multiplying on both sides by \(T_j\) gives \(S_j\) as a fractional linear map, so its multiplier is \(\lambda_j^3\). Evaluation at the fixed point forces one, giving \(c_j\in8\mathbb Z\) and separate inversion invariance. Take positive charges.

Expand in the product of the primary conventions above. The full array is nonnegative integral exactly when the rectangle through \(L(c_j)\) in each variable is. Apply the one-variable extension to slices, which obey the single-variable modular laws by coefficient extraction in the other variables. Every coefficient is a nonnegative integer combination of rectangle entries. The same proof works for values in any additive cone in a vector space once the separate transformation laws hold. No product structure of the coefficients is assumed. This does require integral spacing in each variable. Integral spin alone does not give the individual translation laws.

\section{Product structure is a locality question}\label{sec:3}

Put \(c=24k\). Write \(A=\sum_{i<k} A_i b_i\) in the capacity formula above. Rescale the rectangle along each such axis by replacing the tested entries with two rows

\[   (A_i b_i)_{0\le i< k},\quad (b_k,b_{k+1}).\]

Both have the same sum. In several variables these equations hold with \textbf{every} choice of the other tested indices fixed. Conversely those equations suffice for extension, since each last index can be eliminated and the original free rectangle determines a modular function by products of the basis. Divide a nonzero nonnegative array by its common total in each choice of rows.

We obtain exactly all conditional probability tables where each party can choose a row and the joint marginal of any subset is independent of the other row choices. This is the no-signalling condition. A positive mixture of products of admissible one-variable spectra corresponds exactly to a local table, meaning a mixture of independently specified answers to the two questions at each site. Indeed each one-site table can even be refined into deterministic answers by independently sampling its two rows. An axis with \(\rho\ne0\) has just one row of free entries. This identifies both cones over the reals. For integers one must undo the rescaling. Rational tables without a prescribed vacuum can always be cleared by a common multiple.

The distinction disappears with fewer than two axes having two genuine choices (\(k\ge2\) for an integral pole). Sample the answers on the other axes first, ignoring any deterministic rows, then sample both answers on the remaining axis conditional on them. With two genuine choices, use two outputs in each row and bits \(a,b\) uniform subject to \(a+b=xy\bmod 2\) at questions \(x,y\). No deterministic answers obey all four equations, by summing them. This is the standard Popescu-Rohrlich example. In particular this interpretation concerns \textbf{formal} modular coefficients. It does not say these questions are physical measurements on a CFT. See \href{https://arxiv.org/pdf/quant-ph/0508211}{Barrett} for general no-signalling state spaces and \href{https://arxiv.org/pdf/quant-ph/0102024}{Werner and Wolf} for the binary full-correlation criterion for this class of examples.

\section*{AI use declaration}
The author directed the research. OpenAI coding agents drafted the
text, compared prior work and developed all proofs, including the scalar coefficient bounds
in Section~\ref{sec:1}, the rectangular test in Section~\ref{sec:2}
and the interpretation in Section~\ref{sec:3}. A separate AI reader
examined the scalar and rectangular tests.
There has been no external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}